\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{float,etoolbox}
\usepackage{hyperref}
\definecolor{inkblue}{RGB}{26,69,101}
\definecolor{treered}{RGB}{145,61,38}
\definecolor{softteal}{RGB}{29,99,93}
\colorlet{navy}{inkblue}
\colorlet{rust}{treered}
\colorlet{sea}{softteal}
\colorlet{ice}{inkblue!6}
\hypersetup{colorlinks=true,linkcolor=inkblue,citecolor=softteal,urlcolor=inkblue,
 pdfauthor={Eren Ercan},bookmarksnumbered=true,bookmarksdepth=2}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\AtBeginEnvironment{theorem}{\samepage}
\AtBeginEnvironment{corollary}{\samepage}
\AtBeginEnvironment{proposition}{\samepage}
\AtBeginEnvironment{lemma}{\samepage}
\AtBeginEnvironment{example}{\samepage}
\author{Eren Ercan}
\date{}
\newcommand{\addressline}{\par\medskip
\noindent Eren Ercan\quad\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}\par}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\newcommand{\contents}{\par\medskip\noindent\begin{minipage}{\linewidth}
\small\pdfbookmark[1]{Contents}{front-contents}\tableofcontents
\end{minipage}\par\smallskip}
\newcommand{\pfat}[1]{\hyperref[proof:#1]{\ref*{#1}}}
\newcommand{\proofmark}[1]{\leavevmode\phantomsection\label{proof:#1}\ignorespaces}

\newcommand{\one}{\mathbf 1}

\DeclareMathOperator{\osc}{osc}

\tikzset{>=Latex,every node/.style={font=\small},ax/.style={->,navy,thick},sig/.style={sea,very thick}}

\newcommand{\TF}{\mathcal N}
\newcommand{\express}{\mathcal G}
\title{Graph cuts, the fan conjecture and the minimum\\number of auxiliary variables}
\hypersetup{pdftitle={Graph cuts, the fan conjecture and the minimum number of auxiliary variables}}
\begin{document}
\maketitle

\begin{abstract}
We disprove the fan conjecture of \v Zivn\'y, Cohen and Jeavons in every arity at least five. The five-variable example $\min(3,2x_1+x_2+x_3+x_4+x_5)$ requires one auxiliary bit. No nonnegative sum of upper and lower fans represents it, even modulo arbitrary unary costs. We characterize all five-variable Boolean costs expressible by binary submodular functions. Modulo affine functions their cone is the five-variable linear rank cone modulo modular functions. Of its 7,938 extreme rays, 279 belong to the fan cone. Each ray needs at most five auxiliary vertices, and any cost in the cone needs at most 130.

For a connected matroid on at least three elements, every cut representation of its rank encodes the inclusion order of its cyclic flats. When the cyclic flats are the ideals of $t$ ordered blocks and each component has at least three elements, the minimum auxiliary count is $t$ plus the minimum for the rank table on the ideals. The formula persists for errors of oscillation below $1/8$. The cut ranks are precisely the gammoid ranks for ternary matroids and for all matroids of rank or corank at most three.
\end{abstract}

\section{One auxiliary bit}
A graph cut can minimize certain functions of many bits in a single computation. Which functions admit such a representation, and how many extra bits do they require?

Identify an assignment of $n$ bits with its support $A\subseteq S=[n]$. A finite Boolean cost $f$ is submodular if
\[
        f(A)+f(B)\ge f(A\cap B)+f(A\cup B).
\]
We write $\express_n$ for the functions obtained by minimizing a sum of unary and binary submodular functions over any finite number of extra bits. Allow additive constants. These functions are submodular by applying the inequality to minimizing extensions of two assignments.

Recall the fans in \cite[Definition 5]{zcj}. A lower fan is determined by an antichain of subsets whose pairwise intersections all equal their common intersection. Its value is $-2$ on subsets of the common intersection, $-1$ on the remaining subsets of any member, and zero otherwise. Upper fans are obtained by complementing the arguments of lower fans. Singleton families give two-valued functions, and constant functions may be included. Every fan is expressible by binary submodular costs \cite[Theorem 8]{zcj}. Conjecture 20 of that paper asks whether these functions generate $\express_n$ by nonnegative sums. The authors prove the characterization through four variables.

\begin{theorem}[The fan conjecture]\label{refute}
The fan conjecture fails first at arity five. In each arity $n\ge5$ there is an example depending on every variable, expressible with one auxiliary bit and outside the fan cone even after adding arbitrary constants and unary costs.
\end{theorem}

\begin{proof}\proofmark{refute}
For five bits let $w=(2,1,1,1,1)$. In all arities at least six take all weights equal to one. Set
\begin{equation}\label{cap}
        f(A)=\min(3,w(A))=\min_{y\in\{0,1\}}\left(3y+\sum_i w_i x_i(1-y)\right),
\end{equation}
where $w(A)=\sum_{i\in A}w_i$. Every mixed coefficient is nonpositive. The auxiliary bit chooses between the total weight present and the constant three. Figure~\ref{fig:cap} shows how ties determine the extreme ray.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\normalsize}]
\foreach \j/\w in {1/2,2/1,3/1,4/1,5/1}{
\node[draw=navy,circle,inner sep=2.1pt](x\j)at(0,4.5-.93*\j){$x_{\j}$};}
\node[draw=sea,very thick,circle,inner sep=3pt](y)at(3.7,1.71){$y$};
\node[draw=navy,circle,inner sep=3pt](z)at(6.12,1.71){$0$};
\foreach \j/\w in {1/2,2/1,3/1,4/1,5/1}
 \draw[ax](x\j)--node[pos=.32,fill=white,inner sep=1pt]{$\w$}(y);
\draw[->,rust,very thick](y)--node[above]{$3$}(z);
\node[navy] at (3.75,3.74){$y=0\colon\ w(A)$};
\node[rust] at (3.75,-.32){$y=1\colon\ 3$};
\begin{scope}[xshift=8.43cm]
\node[anchor=west]at(-.6,3.72){$w(A)=3$};
\foreach \j/\i/\start/\a in {0/2/0/1,1/3/1.65/1,2/4/3.3/1}{
 \draw[sea,thick,fill=sea!7] (\start,2.04)rectangle + (1.65,.88);
 \node[sea]at(\start+.825,2.48){$x_{\i}$};}
\draw[rust,thick,fill=rust!7](0,.5) rectangle+(3.3,.88);
\node[rust]at(1.65,.94){$x_1$};
\draw[sea,thick,fill=sea!7](3.3,.5)rectangle+(1.65,.88);
\node[sea]at(4.125,.94){$x_4$};
\draw[densely dashed,navy](0,2.04)--(0,1.38)(3.3,2.04)--(3.3,1.38)(4.95,2.04)--(4.95,1.38);
\node at(2.475,-.3){$g(\{1\})=g(\{2\})+g(\{3\})$};
\end{scope}
\end{tikzpicture}
\caption{Two ways to reach the cap. If $y=0$ the chosen inputs pay for their edges to $y$. If $y=1$ the outgoing edge costs three. At a tie, every tight summand $g$ must be additive on the chosen set and attain its total there. Cancelling the common input $x_4$ forces the displayed equality.}\label{fig:cap}
\end{figure}

For a submodular cost $g$ remove its affine part by setting
\[
  \TF g(A)=g(A)-g(\varnothing)-\sum_{i\in A}(g(S)-g(S\setminus i)).
\]
We use $S\setminus i$ for deletion of $i$. This is a linear projection onto normalized monotone submodular functions with zero final marginal in each coordinate, called tight polymatroids. Indeed the final marginal is the smallest one by diminishing returns. Constants and unary costs disappear. Our $f$ is already tight.

We first prove extremality among tight polymatroids. Suppose $f=g+h$ there. On a set $A$ of weight at most three, equality in the singleton subadditivity bound forces $g(A)$ to be the sum of its singleton values. On a set of weight at least three, monotonicity forces $g(A)=g(S)$. Every triple of unit weights has weight three. Comparing such triples shows that the unit weights all have the same singleton value $b$ under $g$, with $g(S)=3b$. In the five-variable case the comparison in Figure~\ref{fig:cap} gives $g(\{1\})=2b$. Hence $g=bf$.

A projected lower fan has integral coordinates and total value at most two. Indeed the unprojected fan is increasing with range at most two, and projection only subtracts nonnegative final marginals after centering. If the projected fan were a nonzero multiple of $f$ the multiple would be a positive integer, by a unit singleton. This is impossible since $f(S)=3$.

For the upper fans complement first. Complementation followed by projection is an involution on tight functions, given by
\[
             r^\perp(A)=r(S\setminus A)-r(S)+\sum_{i\in A}r(\{i\}).
\]
It takes a projected upper fan to a projected lower fan. Here $f^\perp(A)=\min(w(A),w(S)-3)$, again with a unit singleton and total at least three. The same argument excludes upper fans. Extremality forces each nonzero projected summand of any fan decomposition to lie on the ray of $f$, completing the proof.
\end{proof}

\contents
\begin{table}[H]
\pdfbookmark[1]{Table of results}{front-results}
\centering\small
\caption{Table of results. The numbers in the last column link to the proofs.}\label{tab:results}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.228\linewidth} >{\raggedright\arraybackslash}X >{\raggedleft\arraybackslash}p{.105\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Proofs\\
\midrule
At least five variables & A single auxiliary bit gives a counterexample to Conjecture~20 in every arity. & \pfat{refute}\\
Five variables & The linear rank cone gives 1,900 tests. Fans miss 7,659 of the 7,938 extreme rays modulo affine functions. & \pfat{five}\\
Cyclic flats given by ideals of $t$ blocks & If components have size at least three, the minimum is $t$ plus the count on the ideals, even at error oscillation below $1/8$. & \pfat{boolean}\\
Ternary matroids or at most seven elements & A rank has a cut representation if and only if it comes from a gammoid. & \pfat{ternary}\\
Rank or corank at most three & Cut ranks coincide with gammoid ranks. A line count gives a test with an error bound. & \pfat{lines}, \pfat{linestab}\\
Primitive extreme rays & A test on the total rank and the dual total rank characterizes the fans. & \pfat{fan}\\
Rational costs on five bits & A violated inequality or a construction using at most 130 auxiliary vertices in polynomial bit time. & \pfat{compile}\\
Connected matroids on at least three elements & Least minimizers embed the cyclic flats. For a chain, one auxiliary component must reach its height. & \pfat{embed}, \pfat{chains}\\
Rational costs of any arity & Reduction to ranks with Boolean cyclic flats increases the finite minimum by precisely the arity. & \pfat{universal}\\
\bottomrule
\end{tabularx}
\end{table}

\section{Which extreme rays are fans?}
An extreme ray below means one after removing the affine part. For an integral generating vector use the primitive one, so the coordinates have greatest common divisor one.

\begin{theorem}\label{fan}
Let $r$ generate an extreme ray of $\TF\express_n$, in primitive integer coordinates. Then it belongs to the projected fan cone if and only if
\[
                          \min(r(S),r^\perp(S))\le2 .
\]
In particular a connected matroid on at least two elements has rank in the projected fan cone precisely when its rank or corank is at most two.
\end{theorem}
\begin{proof}\proofmark{fan}
In a fan decomposition every projected summand lies in the same cone by \cite[Theorem 8]{zcj} and must be proportional to $r$. Primitivity implies a nonzero proportionality factor is an integer. The total value argument of Theorem~\ref{refute} applies to $r$ or its complement. The involution preserves primitivity since it is integral in both directions on tight functions.

Conversely any integer polymatroid of total one is the indicator of meeting some nonempty set. It is a lower fan up to scaling and an additive constant. At total two ignore loops. The rank-one elements fall into parallel classes, declaring two equivalent if their joint rank is one. Transitivity follows by submodularity, as does rank one on a whole class. Every set meeting two classes or containing a rank-two element has rank two. With at least two classes, take the lower fan whose members are each class enlarged by all loops. Its value plus two is exactly the rank. With just one class, sum the indicator of meeting any nonloop and that of meeting any rank-two element. With no classes use twice the nonloop indicator. Complementation gives the other case.

For the matroid statement the converse just proved requires no extremality. For necessity the rank of a connected matroid on at least two elements is tight and extreme even among all tight polymatroids. In any such decomposition a summand is additive on independent sets. On a circuit, deleting any one element leaves the same rank, hence also the same value of the summand. Comparing the deleted elements gives equality of their singleton values. Connectivity propagates the equality, and a basis of each subset determines the summand by monotonicity. The argument for projected fans now applies.
\end{proof}

\section{The cone on five variables}
Let $\mathcal L_5$ be the closed cone generated by ranks of five subspaces, evaluated on all their subfamilies. Dougherty, Freiling and Zeger \cite[\S4]{dfz} describe this cone by the elemental polymatroid inequalities, the indicated instances of Ingleton and the 24 families (1)--(24) in their paper.

\begin{theorem}[Five variables]\label{five}
For every finite real-valued cost on five bits,
\[
                   f\in\express_5\quad\Longleftrightarrow\quad
                                \TF f\in\mathcal L_5 .
\]
Equivalently one may apply the 80 elementary submodularity inequalities and the permutations of (1)--(24) and (36)--(39) of \cite{dfz} to $f$ itself, retaining 1,900 distinct inequalities. Modulo constants and unary costs there are 7,938 extreme rays in 161 orbits. The fan cone contains 279 of the rays in 25 orbits and misses 7,659.
\end{theorem}
\begin{proof}\proofmark{five}
A binary submodular cost is the sum of an affine function and $c x_i(1-x_j)$ with $c\ge0$, by matching the mixed coefficient. This is the cost of a directed edge leaving the chosen side. Edges from a source or to a sink handle linear terms up to constants. Thus expressibility is equivalent to minimizing a directed cut with the visible bits fixed, up to a constant.

We give the conversion to the terminal convention for directed cuts. Normalize by $\TF$, which changes only affine terms. Since the result is monotone, forcing only the one bits onto the source side gives the same minimum as specifying all bits. Subtract the minimum for the empty request by taking the residual network of a maximum source-sink flow. For each cut containing the source its residual capacity is its old capacity minus the flow value. One can now drop the source requirement, since the residual set reachable from the source misses the sink and has no outgoing capacity. Adjoining it to a cut can only decrease the capacity. This gives the directed cut price of the requested terminals. Conversely, given a directed cut price with terminals allowed to join the source side freely, use copies of the visible bits with sufficiently expensive directed edges to the terminals. Each bit equal to one forces its terminal onto the source side, and a zero bit imposes no condition.

To prove necessity we test a directed cut price $h$ on invertible binary matrices. Assign each column $j$ to terminals $A_j$ and give vertex $v$ the set $D_v$ of columns whose minimizing cuts contain it. At row $b$ call a vertex a predictor if that row is in the span of earlier rows and the standard vectors on $D_v$. Take all predictors as a cut. The sink never predicts. An edge $uv$ crosses outwards at most $|D_u\setminus D_v|$ times. Indeed for any set of columns $D$ the number of predictions over all rows is $|D|$, by the successive dimensions of the intersection of the row span with the coordinate subspace. Compare $D_u\cup D_v$ with $D_v$. Hence the prices of any specified predicting terminal sets sum to at most $\sum_j h(A_j)$.

For Ingleton, letters denote groups of terminals and concatenation means union. Take inputs $u,v,w,x,y$ assigned to $AB,AC,AD,BC,BD$. The rows $u+v+w,u+x+y,v+x,v,w$ admit respectively $A,B,CD,ABC,ABD$ as predictors. This includes overlapping substitutions. For each of the 24 other inequalities, expand the right side minus the left in ranks. The positive terms give columns and the negative terms give required predictors, with repetitions. The matrices in \texttt{five-protocols.tsv} are specified by row masks with column one the low bit. To check a prediction erase the columns known to that letter and reduce the row against earlier rows with those columns erased. The remainder must vanish. The script \texttt{five\_readers.py} checks all coefficients, all 515 predictions and full rank of the 24 matrices, with 206 rows in total.

Conversely \texttt{five-rays.tsv} lists 162 integer vectors in mask order, least significant bit first for the first terminal. For each, check nonnegativity on all 1,905 rows including monotonicity. Its tight rows have rank 30, witnessed by reduction modulo 1009. Thus the vectors are extreme. Enumerating the permutations gives disjoint orbits totalling 7,943 rays, the full count of \cite[\S4]{dfz}. This last count is the enumeration input to our proof. Each representative is a directed cut, by the construction and rational verification below, which use only the preceding conversion to residual networks. Sums and scalings preserve representability.

 The five monotonicity inequalities become identities under $\TF$, and the remaining inequalities are invariant under adding affine functions. This gives the tests on the original table. The cone $\mathcal L_5$ splits as a direct sum of the tight part and the nonnegative modular cone by projection and the five final marginals. Removing the five modular rays from the 7,943 rays of \cite{dfz} removes one orbit. Applying Theorem~\ref{fan} to the remaining primitive vectors in \texttt{five-rays.tsv} gives the counts shown here.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Orbit size&1&5&10&12&15&20&30&60&120\\
Tight orbits&4&8&16&2&4&12&19&78&18\\
Fan orbits&4&5&9&0&2&2&3&0&0\\
\bottomrule
\end{tabular}
\end{center}
We can also test whether the auxiliary vertices may be independent, meaning that no two share an edge. The criterion below gives the following finer count. Each entry gives the number of rays and, in parentheses, the number of orbits.
\begin{center}
\begin{tabular}{@{}lrr@{}}\toprule
 & Independent auxiliaries & Interaction necessary\\\midrule
In the fan cone &119 (16)&160 (9)\\
Outside the fan cone&135 (9)&7,524 (127)\\\bottomrule
\end{tabular}
\end{center}
\end{proof}

\paragraph{Independent auxiliary bits.}
When there are no interactions among auxiliary bits the class, modulo affine costs, consists of sums of weighted caps. Indeed minimizing a single bit gives $\min(0,b-\sum w_i x_i)$ with $w_i\ge0$, and visible edges are caps up to affine terms. Each projected cap $r$ has
\[
                 r(A)=\min\Big(r(S),\sum_{i\in A}r(\{i\})\Big).
\]
Before saturation the summands are additive, even after projection. At saturation the projected value is at least $r(S)$ since the removed final marginals are nonnegative, so monotonicity gives equality. Conversely a tight cost satisfying the formula is itself a weighted cap. For an extreme ray every nonzero projected cap in a decomposition is proportional to the ray. This proves the test used in the five-variable count. In particular a connected matroid rank with at least two elements permits independent auxiliary bits precisely for a uniform matroid. The general case consists of direct sums of uniform matroids, by restricting to components.

\begin{proposition}\label{ties}
In arbitrary arity the extreme rays admitting independent
auxiliaries have the following description. Delete loops and
take a tight cap $r(A)=\min(c,w(A))$ with positive singleton
weights $w_i=r(\{i\})$ and $c=r(S)>0$. The ray is extreme
precisely when the vectors
\[
               (\one_A,-1),\qquad w(A)=c,
\]
have rank equal to the number of remaining elements. In that
case it is extreme even among tight polymatroids.
\end{proposition}
\begin{proof}
A tight summand in any decomposition vanishes on loops.
On the other elements let $b_i$ be its singleton values and
$b$ its total. Subadditivity forces the summand to equal
$\sum_{i\in A}b_i$ whenever $w(A)\le c$, and monotonicity
forces it to equal $b$ whenever $w(A)\ge c$. Thus $(b_i,b)$
solves the tie equations. Full indicated rank gives proportionality.
Otherwise perturb $(w_i,c)$ in both directions along a second
solution, preserving positivity and every strict comparison.
Both caps remain tight since each deletion still attains the
cap. They retain the prescribed singleton and total values and
average to $r$, giving a nontrivial decomposition by cuts.
\end{proof}

\section{Constructing the cut}
\begin{proposition}\label{compile}
For rational inputs of arity five one can return either a violated test or a graph with at most 130 auxiliary vertices, in polynomial bit time. The graph represents the cost up to an explicitly returned affine function.
\end{proposition}
\begin{proof}\proofmark{compile}
For a nonzero tight vector passing the tests find a listed tight ray annihilating every tight inequality of the vector. Such a ray exists by taking a generator of the minimal face. Subtract the largest nonnegative multiple allowed by the tests. The multiple is the minimum ratio of the current slack to the ray slack over tests with positive ray slack. Each step reaches a proper face while preserving the prior equalities. The tight space has dimension 26, hence at most 26 rays are needed.

The table \texttt{five-rays.tsv} constructs each ray by sums, caps and duals of indicators. Maintain a graph with the five terminals as pure sources and a single sink. Sums use disjoint interior vertices and identify corresponding terminals and sinks. For a cap, add an edge from the old sink to a new one. For a dual, reverse the edges, make the old sink the source and add edges from the old terminals to a new sink of capacities $r(\{i\})$. For a fixed terminal set $A$ on the new source side the cost is $r(S\setminus A)+\sum_{i\in A}r(\{i\})$, since the original terminals are pure sources. This is increasing in $A$. Take the residual network as in Theorem~\ref{five}, which subtracts $r(S)$. Attach fresh source terminals by edges of capacities $r(\{i\})$. These suffice because the increase from requesting any one terminal is bounded by its singleton price in the dual, which is at most the indicated capacity.

In \texttt{five\_cuts.py} these operations give at most 37 auxiliary vertices for each ray, checked by building all 162 graphs and verifying all $162\cdot32$ minimum cuts in rational arithmetic. We can greatly reduce this count.

Pin all five terminals to their specified sides, which preserves
the value because they are pure sources. For each mask record the
least and greatest minimizing source sets. These are given by
reachability from the source and the complement of reverse
reachability from the sink in a residual graph. Contract vertices
with identical membership lists over all 32 least sets, or use all
32 greatest sets. Every mask retains an optimum, so the values
are unchanged. More generally, two vertices can be identified
if no mask forces them onto opposite sides. Indeed for each
mask either both are absent from the least set or both belong
to the greatest, unless one is forced in and the other out.
Repeat the contractions, keeping the better of the two starting
choices. A vertex may be identified with a terminal or the sink.
Freeing the unrequested terminals at the end still gives the
same prices, by monotonicity of the pinned table.

The exact recheck on the contracted graphs gives, in order of
auxiliary count from zero to five, $2,24,34,67,30,5$ representatives
including the modular orbit. Thus $26\cdot5=130$ vertices suffice.
When summing graphs one may pin all visible bits, so the
contractions need not preserve the pure source convention. All dimensions, table sizes and iteration counts are bounded independently of the input bit length. The operations on rational numbers therefore take polynomial bit time. The construction concerns local terms. In an objective with overlapping terms one identifies the common input bits and gives each term its own auxiliary vertices. The affine part is absorbed by unary costs.
\end{proof}

\section{How many auxiliary bits does a rank need?}

Write $k(f)$ for the minimum number of auxiliary bits in a representation by quadratic submodular costs. Constants and affine functions may be added freely. Put $k(f)=\infty$ if there is no representation. We first ask how many auxiliary bits must interact, allowing any number of additional disconnected terms.

A cyclic flat of a matroid is a flat $F$ such that deleting any one element from $F$ preserves its rank. Write $\mathcal Z$ for the family ordered by inclusion and $h(\mathcal Z)$ for the largest number of strict inclusions in a chain. We use the rank formula
\begin{equation}\label{flatcost}
     r(X)=\min_{F\in\mathcal Z}\big(r(F)+|X\setminus F|\big).
\end{equation}
Indeed close $X$ and remove the coloops of the resulting restriction. Every such element belongs to $X$, and each removal lowers the rank by one. The remainder is a cyclic flat. The opposite inequality follows by adding the missing elements individually. See also Bonin and de Mier \cite{bonin}.

\begin{theorem}\label{embed}
Let $r$ be the rank of a connected matroid on at least three elements. In any representation using $k$ auxiliary bits, the least minimizing auxiliary sets at the cyclic flats give an order embedding
\[
                 \mathcal Z\lhook\joinrel\longrightarrow 2^{[k]} .
\]
In particular $k\ge h(\mathcal Z)$. The same embedding conclusion holds for any represented cost $g$ for which the oscillation of $g-r$ is strictly less than $1/8$.
\end{theorem}
\begin{proof}\proofmark{embed}
Write the quadratic cost on visible set $X$ and auxiliary set $Y$ as
\[
  b(Y)+\sum_{i\in X} s_i(Y)-\sum_{\{i,j\}\subseteq X} c_{ij}
\]
where $c_{ij}\ge0$ and each $s_i$ is affine and decreasing in $Y$ in the weak sense. The least minimizer $Y_X$ exists and increases with $X$. For $X\subseteq X'$ apply submodularity to $(X,Y_X)$ and $(X',Y_{X'})$. Intersection and union also minimize for the respective requests.

Write $\Delta_i g(X)=g(X\cup i)-g(X)$ for $i\notin X$. Eliminating the auxiliary bits leaves a submodular cost even if all visible pair terms are first removed. Thus for $U\subseteq V$ omitting $i$,
\[
          \sum_{j\in V\setminus U}c_{ij}
          \le\Delta_i g(U)-\Delta_i g(V).
\]
Let $\eta=\osc(g-r)$. Along any maximal chain omitting $i$, the rank marginal changes from one to zero at a single insertion $j$. Before and after this insertion the total incident weights are at most $2\eta$ each. There exists another chain where $j$ is not pivotal. Indeed if $i,j$ are independent insert $j$ first. If they are parallel, connectedness gives a circuit through $i$ avoiding $j$ by taking a circuit through $i$ and a third element. Insert $j$ last. Consequently $c_{ij}\le2\eta$ and $\sum_{j\ne i}c_{ij}\le6\eta$. In particular all visible pair terms vanish for an exact representation.

For $i\in F\setminus G$ with $F,G$ cyclic flats, compare the optimizing affine pieces with their evaluations at $F\setminus i$ and $G\cup i$. They give
\[
     s_i(Y_F)\le\Delta_i g(F\setminus i)+6\eta\le 7\eta,\qquad
     s_i(Y_G)\ge\Delta_i g(G)\ge1-\eta.
\]
Since $s_i$ is decreasing, $Y_F$ cannot be a subset of $Y_G$. This proves order reflection.
\end{proof}

\begin{theorem}\label{chains}
If $\mathcal Z$ is a chain of height $t$ and the matroid is connected on at least three elements, then $k(r)=t$. Moreover in every representation some connected component of the graph induced by the auxiliary bits contains at least $t$ vertices. This gives a strict hierarchy for every $t\ge1$, even allowing sums of arbitrarily many terms.
\end{theorem}
\begin{proof}\proofmark{chains}
Write $\varnothing=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_t=S$ and $P_j=F_j\setminus F_{j-1}$. In \eqref{flatcost} the minimizing index is the length of a prefix. Encode it by $y_1\ge\cdots\ge y_t$ and minimize
\[
 \sum_{j=1}^t\left[(r(F_j)-r(F_{j-1}))y_j+
                    \sum_{i\in P_j}x_i(1-y_j)\right]
             +(|S|+1)\sum_{j<t}y_{j+1}(1-y_j).
\]
The penalty enforces the prefix condition. Theorem~\ref{embed} proves minimality. For the component claim, minimizations on separate auxiliary components add. Extremality of the connected rank, proved in Theorem~\ref{fan}, forces each nonzero projected summand to be a positive multiple of the rank. Remove its affine part and rescale to apply the same lower bound.

For $t\ge2$ take $t$ consecutive pairs, with independence meaning at most $j$ chosen among the first $j$ pairs for each $j$. This is a matroid since if an independent set is smaller than another, the latter has an extra element beyond the last prefix tight for the smaller set. The only cyclic flats are the prefixes. Indeed a set of rank $r$ has a largest prefix tight for one of its bases, and its closure is that prefix together with the remaining basis elements, which are coloops in the closure. Each prefix is a flat and stays spanning there on deleting one point, by choosing one point per pair. The circuit consisting of one point from each earlier pair and both points from the last pair connects the pairs, and either point of each earlier pair may be used. For $t=1$ take the rank-one matroid on three elements.
\end{proof}

\section{Eliminating one auxiliary bit per block}

Let nonempty blocks $P_1,\ldots,P_t$ partition $S$. Suppose the cyclic flats are exactly the sets $P(I)=\bigcup_{i\in I}P_i$ for the order ideals $I$ of a partial order on $[t]$. An ideal contains every predecessor of each of its members. Write $\rho(I)=r(P(I))$. For a function $f$ on a specified domain of bit strings let $k_\delta(f)$ be the least auxiliary count giving oscillation of the error at most $\delta$ on that domain. Values elsewhere are free. Thus $k_0=k$ because a constant may be added.

\begin{theorem}[Ideals of blocks]\label{boolean}
If every component of the matroid has at least three elements, then for $0\le\delta<1/8$,
\[
         \boxed{\quad k_\delta(r)=t+k_\delta(\rho).\quad}
\]
The formula includes infinity. In particular when every block union is a cyclic flat, $t$ bits suffice exactly when the multilinear polynomial of $\rho$ has degree at most two.
\end{theorem}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.2cm,y=.76cm]
\foreach \x/\l/\r in {0/{\varnothing}/{13},2/{1}/{13},4/{12}/{123},6/{123}/{123}}{
 \node[navy] at (\x,2) {$\l$};}
\foreach \x/\v in {0/000,2/100,4/110,6/111}{
 \node[draw=sea,rounded corners,fill=sea!7,inner sep=5pt] at (\x,.65) {$\mathtt{\v}$};
 \draw[ax] (\x,1.64)--(\x,1.14);}
\foreach \x/\lbl in {0/1,2/2,4/3}{
 \draw[ax] (\x+.43,2)--(\x+1.57,2);
 \draw[->,very thick,rust] (\x+.54,.65)--node[below]{$y_{\lbl}$}(\x+1.46,.65);}
\node[anchor=west] at(6.65,2){ideal};
\node[anchor=west] at(6.65,.65){selected bits};
\end{tikzpicture}
\caption{On a chain each strict inclusion forces a fresh bit. For incomparable blocks, compare the smallest ideal containing a block with the largest ideal missing it. This identifies one auxiliary coordinate that agrees with the block on \emph{every} ideal.}
\end{figure}
\begin{proof}\proofmark{boolean}
The argument for Theorem~\ref{embed} uses connectivity only to give a circuit avoiding a given parallel element and to exclude loops and coloops. It therefore applies under the component assumption. Let $Y_I$ be the least minimizing set at $P(I)$. For each $i$ let $L_i$ be the principal ideal below $i$ and $U_i$ the complement of the principal filter above $i$, both defined using the weak order. Since $L_i\not\subseteq U_i$, choose a bit in $Y_{L_i}\setminus Y_{U_i}$. By monotonicity it is present on every ideal containing $i$ and absent on every other ideal. These $t$ bits are distinct because ideals separate the points of a partial order.

Replace each visible variable in $P_i$ and the selected bit for $i$ by the same variable. Quadratic submodularity is preserved under identification. The remaining minimization gives precisely the old minimum on every ideal, since a minimizing choice survives. This proves the lower bound including the stated error.

Conversely use $t$ auxiliary variables for $I$ and a representation attaining the error for $\rho$. Add $\sum_i\sum_{a\in P_i}x_a(1-y_i)$ and enforce the ideal implications by sufficiently large directed penalties. A finite penalty exceeding the range of the unpenalized cost suffices. By \eqref{flatcost} the error after minimization stays between the smallest and largest errors on ideals. The polynomial assertion follows since on the whole cube a quadratic submodular function has nonpositive mixed coefficients.
\end{proof}

\paragraph{A sharp family.}
For every $t\ge3$ the rank
\[
       r(X)=\min\left(2t-1,\sum_{i=1}^t\min(2,|X\cap P_i|)\right),
       \qquad |P_i|=3,
\]
needs exactly $t+1$ bits. This matroid truncates a direct sum of uniform ranks. Every proper flat is a union of full blocks and singletons from other blocks. These singletons are coloops there. Every proper block union is closed and cyclic, and the whole set is cyclic. The circuits choosing two points in each block show connectedness. On block unions $\rho(I)=2|I|-\one_{\{I=[t]\}}$ has degree $t$ and is a single weighted cap. Even at error $\delta<1/8$ the same count holds. Fix all but three block variables to one. The third mixed difference is $-1$ and an error of oscillation $\delta$ changes it by at most $4\delta$.

\paragraph{Disjoint sums.}
For functions of disjoint variable sets $k(f+g)=k(f)+k(g)$. For the lower bound take the least auxiliary minimizer at the request with every variable of $f$ equal to one and every variable of $g$ equal to zero. Fixing the second group to zero, only bits in this minimizer can be needed for $f$. Fixing the first group to one, all those bits can be pinned to one in computing $g$. The reverse inequality follows by addition.

\section{Matroids and directed cuts}

A gammoid has rank given by the maximum number of vertex-disjoint paths from the requested vertices to a fixed set of targets in a directed graph. The paths may have length zero. Splitting vertices into unit edges and using sufficiently large capacities for the original arcs and the edges to a new sink gives a cut representation.

\begin{theorem}\label{ternary}
For a ternary matroid, a graph cut represents its rank if and only if it is a gammoid. Equivalently it has none of
\[
                       M(K_4),\quad P_7,\quad P_7^*
\]
as a minor. The equivalence with gammoids also holds on every ground set of size at most seven without a field assumption.
\end{theorem}
\begin{proof}\proofmark{ternary}
We give explicit obstructions since in a cut representation the capacities can be arbitrary real numbers. For a monotone cost the minimum with all the specified ones fixed and the other bits free is unchanged. Use the residual construction of Theorem~\ref{five}. Denote by $D_i$ the list of labels known to terminal $i$, where label $j$ is given to terminals $A_j$. For upsets $U_b$ of label sets, suppose
\[
       \sum_b\one_{\{D\in U_b\}}=\sum_{j\in D}a_j
                    \quad\text{for every label set }D.
\]
A cut rank must satisfy
\[
           \sum_b r(\{i:D_i\in U_b\})\le\sum_j a_j r(A_j).
\]
Indeed use a minimizing cut for each $A_j$, giving each vertex the labels of cuts containing it. Each upset yields a feasible cut. On edge $uv$ the number of outgoing crossings is at most the difference of the totals on $D_u\cup D_v$ and $D_v$, so summing capacities proves the inequality. Taking complementary label lists and replacing each upset by $\{D:D^c\notin U_b\}$ preserves the additive violation for the dual rank. This follows by substituting $r^*(X)=r(S\setminus X)-r(S)+|X|$ and using the displayed balance.

For $M(K_4)$ index terminals by pairs of four letters, taking the opposite edge as the matroid element. Give each pair its two letters. Use the four upsets generated respectively by the full set, the pairs $AB,AC,BD$, the pairs $AD,BC,CD$, and the four singletons. Their sum is cardinality, since each triple contains a pair of each type. The prices are $0,3,3,3$ against four triangles of rank two.

For $P_7$ the seven lists are $AD,AE,BD,BE,CD,CE,ABC$. The five sets $A_j$ are the five three-point lines of this simple rank-three matroid. The columns in this order can be taken over $\mathbb F_3$ as $(010),(110),(001),(101),(011),(211),(100)$, where digits denote successive entries. Use the six upsets with generating families
\[
\begin{gathered}
  (A,BC,BD),\ (ACDE),\ (A,B,C,D,E),\\
    (AD,CD,AE),\ (AB,AC,BE,CE,DE),\ (ABC,ABDE).
\end{gathered}
\]
The sum is cardinality plus the indicator of containing $A$, as one checks on the 32 masks. The prices $3,0,3,3,3,1$ give thirteen against twelve. The preceding dual argument treats $P_7^*$.

Cut representation is closed under deletion and contraction by fixing the corresponding bits to zero and one, respectively, and subtracting a constant. Oxley's excluded-minor characterization \cite[Theorem 4.1]{ox} now proves the ternary assertion.

For the small-ground-set assertion consider a minor-minimal nongammoid. Gammoids are closed under duality \cite{gam} and principal extension. For the latter add a new source with edges to all elements of the spanning set. The linkage test asks whether one of these elements can be added to the other starts. Thus both the matroid and its dual are simple without coloops. If the cyclic flats containing an element have a least member, the element is a principal extension on the rest of that member, since a circuit through the element has cyclic closure containing this least flat. Hence no such element occurs. Pass to the dual if necessary so that the rank is at most three. A simple matroid of rank at most two is uniform. In rank three every point must therefore be on at least two lines of size at least three.

On at most six points each point belongs to at most two such lines. Writing $n$ for the number of points and $l$ for the number of lines gives $3l\le2n$ and $n\le\binom l2$. Only the six pairwise intersections of four triples are possible, giving $M(K_4)$. On seven points these counts rule out degree two everywhere. The three lines through a point of degree three partition the other six points into pairs. Every other line must be a transversal of the three pairs, and these transversals cover all six points. Two meeting transversals together with the two lines through the central point on the other pairs give an $M(K_4)$ restriction. Otherwise there are exactly two disjoint transversals, giving $P_7$. This proves the assertion.
\end{proof}

\begin{proposition}\label{universal}
Recognizing cut representations of rational Boolean submodular costs in arbitrary arity reduces to the same problem for matroid ranks whose cyclic flats are exactly the unions of a partition. Moreover for $n$ input variables the reduction increases the minimum auxiliary count by precisely $n$ when it is finite.
\end{proposition}
\begin{proof}\proofmark{universal}
Normalize by $\TF$, clear denominators and add a positive integer modular weight at every coordinate. Call the resulting strictly increasing integer polymatroid $\rho$. Take disjoint blocks of sizes at least three and larger than $\rho(\{i\})$ and set
\[
       R(X)=\min_{I\subseteq [n]}
          \left(\rho(I)+\sum_{i\notin I}|X\cap P_i|\right).
\]
The joint cost in $(X,I)$ is submodular, so $R$ is submodular, monotone and integral, and bounded by cardinality. It is a matroid rank. On a block union $P(J)$ the unique minimizer is $J$, since omitting any included block loses more than its singleton value. After deleting one point its rank stays unchanged, and adding one point outside raises its rank. Hence every block union is a cyclic flat. Conversely if $I$ minimizes at a cyclic flat $X$, any point of $X\setminus P(I)$ is a coloop there and any missing point of $P(I)$ is in the closure. Thus $X=P(I)$. A cut for $\rho$ extends to $R$ by the displayed formula. Substituting a common variable for the bits in each block of any representation of $R$ recovers $\rho$. All initial operations preserve the minimum count. Each block restriction is uniform of positive rank below the block size, hence connected. Apply Theorem~\ref{boolean} to obtain $k(R)=n+k(\rho)$.
\end{proof}

\clearpage
\section{Rank three and larger families of cyclic flats}

A line in a simple matroid is a rank-two flat. Say that a pair of flats $F,G$ is modular if $r(F)+r(G)=r(F\cup G)+r(F\cap G)$. We first give a test in which every capacity may be real.

\begin{theorem}\label{lines}
For a matroid of rank or corank at most three, its rank is representable by a cut if and only if it is a gammoid. In the rank-three case simplify the matroid and list its lines of size at least three. The test is
\[
      \boxed{\quad \sum_{L\in\mathcal L}(|L|-2)
                \le \left|\bigcup_{L\in\mathcal L}L\right|-3
            \quad\text{for every family of at least two such lines.}\quad}
\]
In arbitrary rank the equivalence holds for every simple matroid in which any two incomparable proper cyclic flats are disjoint or meet in a single point and form a modular pair in the latter case. Under this hypothesis a cut rank is even a strict gammoid.
\end{theorem}

Ingleton and Piff \cite{gam} proved that every rank-three gammoid is strict. The issue here is how to deduce the flatness inequalities directly from a real cut. Two disjoint lines can have minimum cuts that overlap away from the terminals. The following count retains these intersections in the argument.

\begin{proof}\proofmark{lines}
For a finite family $\mathcal F=(F_i)_{i=1}^l$ write
\[
 J_r(\mathcal F)=
       \sum_{\varnothing\ne I\subseteq[l]}(-1)^{|I|+1}
                    r\Big(\bigcap_{i\in I}F_i\Big).
\]
The flatness criterion \cite[Theorem 3.2]{olarte} says that a finite matroid is a strict gammoid precisely when $r(\bigcup F_i)\le J_r(\mathcal F)$ for every family of flats. Here strict means that the directed graph has every vertex in the ground set. It suffices to test antichains of proper cyclic flats. Indeed, if $e$ is a coloop in a flat $F_i$, removing it from that flat leaves a flat. Every intersection containing this occurrence of $e$ drops in rank by one. The alternating changes cancel when $e$ occurs elsewhere. Otherwise $J_r$ drops by one and the union rank drops by at most one. Thus a violation persists. After these removals, nested members cancel by inclusion-exclusion, and a family containing the ground set gives equality.

Take minimum cuts $X_i$ for the members of such an antichain, in the representation with free unrequested terminals. Write $c(X)$ for outgoing capacity. A minimum cut for a flat contains precisely its terminals, since adding any outside terminal raises the rank. Remove vertices with no directed positive-capacity path to the sink, which may always be placed on the requested side for free. Simplicity keeps every terminal in the graph. Thus no nonempty set avoiding the sink has zero capacity.

For modular flats $F,G$, submodularity forces the intersection of any two corresponding minimum cuts to be a minimum cut for $F\cap G$, since the union costs at least $r(F\cup G)$. In particular for flats meeting at $p$ in our antichain this intersection has capacity one. A point and any flat form a modular pair. It follows by further intersections that the common cut of any two or more members through $p$ has capacity one, and that meeting a further cut for a flat missing $p$ leaves the empty set.

\paragraph{Counting a directed edge.}
Define $J_c$ by the same alternating formula on vertex sets. For each arc $uv$, its coefficient in $J_c((X_i)_i)$ is
\[
     \one_{\{u\in\bigcup X_i\}}-
             \one_{\{\text{some }X_i\text{ contains both }u,v\}} .
\]
In particular $J_c$ is nonnegative and dominates the capacity of the union. The increment on adding $X_i$ is $c(X_i)-J_c((X_i\cap X_j)_{j<i})$, using zero for an empty list.

Group these earlier intersections by the point $p$ of $F_i\cap F_j$ when it exists. Within one group every nonempty subfamily has common cut of capacity one, so the group contributes one. Intersections between groups, or between a group and any remaining member, are empty by the preceding modularity argument. The remaining members together contribute a nonnegative amount by the arc count. Thus the increment is at most $r(F_i)$ minus the number of points shared with earlier members. This is precisely the increment of $J_r$. Hence
\[
 r\Big(\bigcup F_i\Big)\le c\Big(\bigcup X_i\Big)
              \le J_c((X_i)_i)\le J_r(\mathcal F).
\]
This proves the arbitrary-rank assertion.

In simple rank three, the nonempty proper cyclic flats are just the listed lines. Two meeting lines are modular. For two or more distinct lines the union has rank three and $J_r=2|\mathcal L|-\sum_p(d_p-1)$, where $d_p$ counts lines through a point of the union. This gives the displayed test. Ranks at most two follow from uniform ranks after simplification. Loops and parallel elements can be restored in a linkage graph by isolated vertices and fresh sources leading to their old representatives. Simplification is a restriction, and both gammoids and cut ranks are closed under duality. For cuts in the Boolean formulation, complement all bits and add a modular term. This proves the corank assertion.
\end{proof}

For instance the four lines of $M(K_4)$ give $4>6-3$, and the five of $P_7$ give $5>7-3$. The test also gives a polynomial recognition algorithm in rank three. Select a set of lines with profit $|L|-2$ per line and cost one per point covered. Force each possible pair of distinct lines in turn. The remaining maximization is a maximum closure problem, with an arc of large capacity from each line to each incident point. A profit above $-3$ rejects the matroid.

\begin{proposition}[Stability of the line test]\label{linestab}
Suppose some $l\ge2$ lines violate the displayed test by $b>0$. If a directed cut price $h$ has $|h(S)-r(S)|\le\epsilon$ on every subset of the simplified ground set, then
\[
       b\le\left(1+l+\binom l2+10\binom l3\right)\epsilon .
\]
\end{proposition}
\begin{proof}\proofmark{linestab}
Use the cuts $X_i$ for these lines at price $h$. In the increment argument write $Z_j=X_i\cap X_j$ for $j<i$. Whenever $F_i,F_j$ meet at $p$, submodularity gives $c(Z_j)\le1+3\epsilon$. If $F_k$ misses $p$, then $c(Z_j\cap X_k)\le5\epsilon$, since $Z_j\cup X_k$ contains $p$ and $F_k$ and has capacity at least $3-\epsilon$.

For each shared $p$ let $Y_p$ be the union of the $Z_j$ belonging to its group. Then $c(Y_p)\ge1-\epsilon$. In the arc count for $J_c((Z_j)_{j<i})$, start by counting all the outgoing arcs of the $Y_p$ with multiplicity. If an arc leaves $Y_p$ and its tail also lies in a $Z_k$ outside that group, discard this occurrence. Every retained occurrence is counted by $J_c$ and is unique. The discarded capacity is at most the sum of $c(Z_j\cap X_k)$ over ordered pairs $j,k<i$ with $j$ in a point group and $k$ outside it. Indeed the tail lies in some such $Z_j$ and the head is outside $Z_j$. Each triple of indices costs at most $10\epsilon$ over all increments. There are at most $\binom l2$ point groups in total. Allowing $\epsilon$ for each line and for the union gives the claim.
\end{proof}

\paragraph{Open question.}
The companion paper \cite{newm} finds three eight-element cut ranks requiring halves. Is there a universal positive integer $d$ such that every real cut rank multiplied by $d$ admits integral capacities?

\clearpage
\begingroup\small
\phantomsection\endgroup

\addressline
\end{document}